\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{Mechanism Design in Lean~4: Myerson's Lemma, Vickrey Auctions, and VCG Mechanisms}
\author{Contributed by Jaden Wong}
\date{December 28, 2026}

\begin{document}
\sloppy
\maketitle

\begin{abstract}
We present a self-contained, zero-import Lean~4.37.1 formalization (\texttt{MyersonVCG.lean}, namespace \texttt{MyersonVCG}, 2{,}923 lines, 132{,}856 bytes) of foundational results in single-parameter and combinatorial mechanism design. Built strictly over Lean's core library---with no Mathlib dependencies, no \texttt{sorry}s, no \texttt{admit}s, no \texttt{native\_decide}, no \texttt{unsafe} code, and no custom axioms---the formalization establishes: (i)~an exact rational ordered field $\mathbb{Q}$ constructed as a quotient of integer--positive-natural pairs with computable equality and order decision procedures (\texttt{eqBool}, \texttt{leBool}) and an Archimedean squeeze principle; (ii)~finite sums over $\mathrm{Fin}\,n$ and general lists, profile updates, and single-parameter mechanism properties including dominant-strategy incentive compatibility (DSIC), individual rationality (IR), normalization, no positive transfers (NPT), and monotonicity; (iii)~necessary monotonicity and the DSIC payment sandwich inequality for arbitrary allocation rules, together with a concrete non-monotone impossibility witness; (iv)~Myerson's Lemma for piecewise-constant (step-function) allocation rules with arbitrary tie-breaking values at breakpoints, proving exact $\mathrm{DSIC} \iff \mathrm{Monotone}$ characterization, the explicit normalized payment formula, uniqueness via an Archimedean squeeze over~$\mathbb{Q}$, representation independence, IR, and NPT; (v)~the Vickrey second-price single-item auction for arbitrary $n \ge 1$ bidders with deterministic lowest-index tie-breaking, realized as an exact $1$-step instance of Myerson's representation to obtain DSIC, normalization, IR, NPT, winner uniqueness/existence, and social-welfare efficiency; (vi)~Groves and Vickrey--Clarke--Groves (VCG) mechanisms over arbitrary finite nonempty outcome sets~$\Omega$, proving efficiency, DSIC, NPT, IR, and exact unification with the single-item Vickrey auction on $\Omega = \mathrm{Option}\,(\mathrm{Fin}\,n)$; and (vii)~five kernel-verified multi-bidder witnesses discharged by \texttt{decide}. All 30 audited declarations compile under Lean~4.37.1 with exit code~0, zero errors, zero warnings, and only standard Lean axioms (28 using \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}; 2 using \texttt{propext} and \texttt{Quot.sound}).
\end{abstract}


\section{Introduction}
A central question in algorithmic game theory is how to allocate scarce resources among strategic agents whose private valuations are unknown to the designer. For single-parameter environments, Myerson's Lemma \cite{myerson1981} gives a sharp characterization: an allocation rule is implementable in dominant strategies if and only if it is monotone, and the normalized payment rule is uniquely determined by the allocation rule. For the canonical single-item auction, this recovers Vickrey's second-price sealed-bid auction \cite{vickrey1961}. For general multi-parameter combinatorial environments over finite outcome spaces, the Groves family \cite{groves1973} and its Clarke pivot specialization \cite{clarke1971} yield the Vickrey--Clarke--Groves (VCG) mechanism, simultaneously guaranteeing social-welfare efficiency, dominant-strategy incentive compatibility, no positive transfers, and ex-post individual rationality for nonnegative valuations.

This manuscript accompanies a single-file, zero-import Lean~4.37.1 formalization (\texttt{MyersonVCG.lean}, namespace \texttt{MyersonVCG}, 2{,}923 lines, 132{,}856 bytes). Every theorem is verified directly by the Lean~4.37.1 kernel \cite{moura2021} using only Lean's core library. No external libraries, Mathlib, \texttt{sorry}, \texttt{admit}, \texttt{native\_decide}, \texttt{unsafe}, or custom axioms are used. The full \texttt{\#print axioms} transcript covering 30 key declarations is recorded in \texttt{anc/verification.log}.

\section{Exact Rational Arithmetic (\texorpdfstring{\texttt{Q}}{Q})}
\label{sec:q}

Because the formalization imports zero libraries, we first construct an exact ordered field $\mathbb{Q}$ (type \texttt{MyersonVCG.Q}) from scratch.

\begin{definition}[Raw Fractions and Quotient Construction]
A raw fraction \texttt{QRaw} consists of a numerator $num \in \mathbb{Z}$, a denominator $den \in \mathbb{N}$, and a proof $0 < den$. Define cross-multiplication equivalence by
\[
a \approx b \iff a.num \cdot \mathrm{Int.ofNat}(b.den) = b.num \cdot \mathrm{Int.ofNat}(a.den).
\]
We prove reflexivity, symmetry, and transitivity (\texttt{QRaw.equiv\_trans}) via right cancellation of positive integers, register the resulting \texttt{Setoid QRaw}, and define \texttt{Q} as the quotient \texttt{Quotient QRaw.setoid}.
\end{definition}

We lift raw addition (\texttt{rawAdd}), negation (\texttt{rawNeg}), multiplication (\texttt{rawMul}), and total multiplicative inverse (\texttt{rawInv}, mapping $0 \mapsto 0$) to \texttt{Q}, establishing all commutative-ring and field axioms including \texttt{add\_comm}, \texttt{add\_assoc}, \texttt{left\_distrib}, \texttt{right\_distrib}, \texttt{zero\_ne\_one}, \texttt{mul\_inv\_cancel}, \texttt{inv\_mul\_cancel}, \texttt{mul\_div\_cancel}, and \texttt{div\_mul\_cancel}.

Crucially, to enable direct kernel computation via \texttt{decide} without relying on \texttt{Classical.choice} or \texttt{native\_decide}, we lift cross-multiplication equality and ordering into \texttt{Bool}:
\[
\texttt{eqBool} : \mathbb{Q} \to \mathbb{Q} \to \mathbb{B}, \qquad
\texttt{leBool} : \mathbb{Q} \to \mathbb{Q} \to \mathbb{B}.
\]
We prove well-definedness with respect to \texttt{QRaw.equiv}, define $a \le b$ as $\texttt{leBool}\,a\,b = \mathrm{true}$, define $a < b$ as $a \le b \land \lnot(b \le a)$, and register computable instances \texttt{decidableEqQ}, \texttt{decidableLEQ}, and \texttt{decidableLTQ}. We prove all linear-order and ordered-field laws (\texttt{le\_refl}, \texttt{le\_trans}, \texttt{le\_antisymm}, \texttt{le\_total}, \texttt{add\_le\_add}, \texttt{mul\_nonneg}, \texttt{mul\_pos}, \texttt{inv\_pos\_of\_pos}, \texttt{div\_pos\_of\_pos}) together with the midpoint lemmas (\texttt{lt\_midpoint}, \texttt{midpoint\_lt}) and the Archimedean squeeze principle used for payment uniqueness:

\begin{lemma}[Archimedean Squeeze over $\mathbb{Q}$, \texttt{Q.le\_of\_forall\_pos\_add\_mul}]
For any $a, b, c \in \mathbb{Q}$ with $0 < b$, if $c \le a + \varepsilon b$ for all $\varepsilon \in \mathbb{Q}$ with $0 < \varepsilon$, then $c \le a$. Symmetrically (\texttt{Q.le\_of\_forall\_pos\_sub\_mul}), if $a - \varepsilon b \le c$ for all $\varepsilon > 0$, then $a \le c$.
\end{lemma}
\begin{proof}
Suppose for contradiction that $a < c$, so $0 < c - a$. Setting $\varepsilon = (c - a) / (2b) > 0$ yields $c \le a + \varepsilon b$, hence $c - a \le \varepsilon b$. Multiplying both sides by $2$ gives $2(c - a) \le c - a$, whence $c - a \le 0$, contradicting $0 < c - a$.
\end{proof}

We also define binary maximum \texttt{Q.max} and linear-combination cancellation helpers (\texttt{Q.sub\_sub\_comm\_eq}, \texttt{Q.sub\_sub\_swap\_eq}, \texttt{Q.sub\_add\_sub\_cancel}, \texttt{Q.add\_sub\_add\_left\_eq\_sub}) to keep all mechanism-design proofs concise.

\section{Finite Sums and Single-Parameter Mechanism Design}
\label{sec:single}

We define finite sums \texttt{sumList} over arbitrary lists and \texttt{sumFin} over $\mathrm{Fin}\,n$ (via \texttt{List.finRange n}), coordinate updates \texttt{updateAt}, and punctured sums \texttt{sumOther f i} excluding coordinate~$i$. Using \texttt{List.nodup\_finRange}, we prove the decomposition identity \texttt{sumFin\_split}:
\[
\mathrm{sumFin}\,f = f(i) + \mathrm{sumOther}\,f\,i.
\]

A single-parameter \emph{mechanism} (\texttt{Mechanism n}) pairs an allocation rule $x : (\mathrm{Fin}\,n \to \mathbb{Q}) \to \mathrm{Fin}\,n \to \mathbb{Q}$ with a payment rule $p : (\mathrm{Fin}\,n \to \mathbb{Q}) \to \mathrm{Fin}\,n \to \mathbb{Q}$. Bidder~$i$'s quasilinear utility for true value $v_i$ under bid profile $b$ is $u_i(v_i, b) = v_i \cdot x_i(b) - p_i(b)$, and social welfare is $\mathrm{socialWelfare}\,v\,a = \sum_i v_i a_i$. Given a bid domain $D : \mathbb{Q} \to \mathrm{Prop}$, we formalize:
\begin{itemize}
\item \textbf{DSIC} (\texttt{IsDSICOn D m}): $\forall i, b, v_i, b_i \in D,\; u_i(v_i, (b_i, b_{-i})) \le u_i(v_i, (v_i, b_{-i}))$; specialized to \texttt{IsDSIC} ($D \equiv \mathrm{True}$) and \texttt{IsDSICNonneg} ($D(z) \equiv 0 \le z$).
\item \textbf{IR} (\texttt{IsIROn D m}): $\forall i, b, v_i \in D,\; 0 \le u_i(v_i, (v_i, b_{-i}))$.
\item \textbf{Normalization} (\texttt{IsNormalized m}): $\forall i, b,\; p_i(0, b_{-i}) = 0$.
\item \textbf{NPT} (\texttt{HasNoPositiveTransfers m}): $\forall i, b,\; 0 \le p_i(b)$.
\item \textbf{Monotonicity} (\texttt{IsMonotoneOn D x}): $\forall i, b, z, y \in D,\; z \le y \implies x_i(z, b_{-i}) \le x_i(y, b_{-i})$.
\end{itemize}

\begin{lemma}[DSIC Payment Sandwich, \texttt{dsic\_slice\_sandwich}]
For any single-bid slice $(x, p)$ satisfying DSIC on $D$ and any $z, y \in D$,
\[
z \cdot (x(y) - x(z)) \le p(y) - p(z) \le y \cdot (x(y) - x(z)).
\]
\end{lemma}
\begin{proof}
Applying DSIC to a type-$z$ bidder deviating to $y$ yields $z x(y) - p(y) \le z x(z) - p(z)$, which rearranges via \texttt{Q.sub\_sub\_swap\_eq} to the left inequality. Applying DSIC to a type-$y$ bidder deviating to $z$ yields $y x(z) - p(z) \le y x(y) - p(y)$, which rearranges via \texttt{Q.sub\_sub\_comm\_eq} to the right inequality.
\end{proof}

\begin{theorem}[Necessity of Monotonicity, \texttt{DSIC\_implies\_monotone}]
Every mechanism satisfying \texttt{IsDSICOn D m} has a monotone allocation rule \texttt{IsMonotoneOn D m.x}. Moreover (\texttt{DSIC\_normalized\_ir\_and\_npt}), any normalized \texttt{IsDSICNonneg} mechanism with nonnegative allocations automatically satisfies IR and NPT on $\mathbb{Q}_{\ge 0}$.
\end{theorem}
\begin{proof}
For $z < y$ in $D$, combining the two bounds of the payment sandwich gives $0 \le (y - z)(x_i(y, b_{-i}) - x_i(z, b_{-i}))$. Dividing by $y - z > 0$ yields $x_i(z, b_{-i}) \le x_i(y, b_{-i})$. For IR and NPT, instantiate the slice inequalities at $z = 0$ using $p_i(0, b_{-i}) = 0$.
\end{proof}

As an explicit negative witness, we define the decreasing $1$-bidder rule \texttt{nonMonoAlloc} returning $1$ for $b_0 < 1$ and $0$ for $b_0 \ge 1$, and prove both \texttt{nonMonoAlloc\_not\_monotone} and \texttt{nonMonoAlloc\_not\_implementable} ($\neg \exists p,\; \mathrm{IsDSICNonneg}\,\langle\texttt{nonMonoAlloc}, p\rangle$).

\section{Myerson's Lemma for Step-Function Allocations}
\label{sec:myerson}

To handle piecewise-constant allocation rules with \emph{arbitrary} monotone tie-breaking values at breakpoints (not merely left- or right-continuous rules), we encode each breakpoint as a triple $(t, \mathrm{mid}, \mathrm{hi}) \in \mathbb{Q}^3$.

\begin{definition}[Valid Step Representation, \texttt{StepRepr}]
A \texttt{StepRepr} $s$ consists of a base value $s.\mathrm{base} \in \mathbb{Q}$ and a list of triples $[(t_1, m_1, h_1), \dots, (t_k, m_k, h_k)]$ such that (when $k \ge 1$) $0 \le t_1 < t_2 < \dots < t_k$, $s.\mathrm{base} \le m_1 \le h_1$, and $h_r \le m_{r+1} \le h_{r+1}$ for each $1 \le r < k$ (enforced by \texttt{StepTailValid}).

Its evaluation \texttt{evalStep} and explicit Myerson payment \texttt{myersonPayStep} are defined recursively:
\begin{align*}
\mathrm{evalStep}(b, [], z) &= b,\\
\mathrm{evalStep}(b, (t, m, h)::R, z) &= \begin{cases}
b & \text{if } z < t,\\
m & \text{if } z = t,\\
\mathrm{evalStep}(h, R, z) & \text{if } z > t,
\end{cases}\\[4pt]
\mathrm{myersonPayStep}(b, [], z) &= 0,\\
\mathrm{myersonPayStep}(b, (t, m, h)::R, z) &= \begin{cases}
0 & \text{if } z < t,\\
t(m - b) & \text{if } z = t,\\
t(h - b) + \mathrm{myersonPayStep}(h, R, z) & \text{if } z > t.
\end{cases}
\end{align*}
\end{definition}

Note that at each breakpoint $t_r$, the payment splits naturally into the left jump $t_r(m_r - h_{r-1})$ (charged at $z = t_r$) and the right jump $t_r(h_r - m_r)$ (added for $z > t_r$), summing to $t_r(h_r - h_{r-1})$. We prove \texttt{StepRepr.eval\_mono}, \texttt{StepRepr.pay\_zero}, \texttt{StepRepr.pay\_sandwich}, \texttt{StepRepr.dsic\_slice}, \texttt{StepRepr.pay\_nonneg}, and \texttt{StepRepr.ir\_nonneg} (whenever $0 \le s.\mathrm{base}$).

\begin{theorem}[Payment Uniqueness and Representation Independence]
\label{thm:unique}
Let $s$ be a valid \texttt{StepRepr} and let $p : \mathbb{Q} \to \mathbb{Q}$ satisfy $p(0) = 0$ and the DSIC payment sandwich against $s.\mathrm{eval}$ for all $0 \le z \le y$. Then $p(z) = s.\mathrm{pay}(z)$ for all $z \ge 0$ (\texttt{StepRepr.pay\_unique}). Consequently, any two valid \texttt{StepRepr}s with identical evaluations on $\mathbb{Q}_{\ge 0}$ induce identical Myerson payments on $\mathbb{Q}_{\ge 0}$ (\texttt{StepRepr.pay\_repr\_indep}).
\end{theorem}
\begin{proof}
We proceed by induction on the step list (\texttt{myerson\_unique\_tail}), maintaining an anchor $\mathrm{start}$ lying strictly below the next breakpoint (handling the edge case $t_1 = 0$ at the top level directly via $p(0) = 0$). On any flat interval before the next breakpoint $t$, the sandwich forces $p$ to be constant. At $z = t$, the sandwich on $[\mathrm{start}, t]$ gives $p(t) \le t(m - b)$, while applying the lower bound on $[\max(\mathrm{start}, t - \varepsilon), t]$ for every $\varepsilon > 0$ and invoking \texttt{Q.le\_of\_forall\_pos\_sub\_mul} forces $p(t) \ge t(m - b)$. For $z > t$, we select a flat point $u \in (t, z]$ strictly below the next breakpoint (\texttt{pick\_flat\_point}), using the midpoint $(t + t')/2$ when a subsequent breakpoint $t'$ exists. Applying \texttt{jump\_right\_unique} via \texttt{Q.le\_of\_forall\_pos\_add\_mul} pins down $p(u) - p(t) = t(h - m)$, hence $p(u) = t(h - b)$. Shifting $p'(w) = p(w) - t(h - b)$ resets the anchor to $u$ with $p'(u) = 0$ and completes the induction.
\end{proof}

Lifting to $n$ bidders, a family $S : \mathrm{Fin}\,n \to \mathrm{Profile}\,n \to \mathrm{StepRepr}$ is \emph{opponent-only} (\texttt{IsOpponentOnly S}) if $S(i, \mathrm{updateAt}\,b\,i\,z) = S(i, b)$ for all $i, b, z$. Defining \texttt{myersonMechanism S} pointwise yields \texttt{myerson\_mechanism\_dsic}, \texttt{myerson\_mechanism\_ir\_npt}, and the full characterization:

\begin{theorem}[Myerson's Lemma, \texttt{myerson\_lemma}]
Let $S$ be an opponent-only family of valid \texttt{StepRepr}s representing an allocation rule $x : \mathrm{Allocation}\,n$ on $\mathbb{Q}_{\ge 0}$, i.e., $x_i(z, b_{-i}) = S(i, b).\mathrm{eval}(z)$ for all $z \ge 0$. Then:
\begin{enumerate}
\item $(\exists p,\; \mathrm{IsDSICNonneg}\,\langle x, p\rangle) \iff \mathrm{IsMonotoneOn}\,(0 \le \cdot)\,x$.
\item Every normalized payment rule $p$ making $\langle x, p\rangle$ DSIC on $\mathbb{Q}_{\ge 0}$ satisfies $p_i(b) = S(i, b).\mathrm{pay}(b_i)$ whenever $0 \le b_i$.
\end{enumerate}
\end{theorem}

\section{The Vickrey Second-Price Single-Item Auction}
\label{sec:vickrey}

For any number of bidders $n \ge 1$, we define the highest opposing bid floored at $0$ (\texttt{highestOtherBid b i}, built from \texttt{maxListNonneg}) and deterministic lowest-index tie-breaking: bidder~$i$ strictly beats bidder~$j$ (\texttt{beatsOther b i j}) iff $b_j < b_i \lor (b_j = b_i \land i < j)$. Bidder~$i$ wins (\texttt{vickreyWins b i}) iff $i$ beats every $j \ne i$. The Vickrey mechanism (\texttt{vickreyMechanism n}) sets
\[
\mathrm{vickreyAlloc}_i(b) = \begin{cases} 1 & \text{if } i \text{ wins},\\ 0 & \text{otherwise}, \end{cases}
\qquad
\mathrm{vickreyPay}_i(b) = \begin{cases} \mathrm{highestOtherBid}(b, i) & \text{if } i \text{ wins},\\ 0 & \text{otherwise}. \end{cases}
\]

Crucially, we prove that Vickrey is an exact $1$-step instance of Myerson's representation. Define \texttt{vickreyStepRepr i b} with $\mathrm{base} = 0$ and single step
\[
\bigl[\,(\mathrm{highestOtherBid}(b, i),\; \mathbf{1}[\mathrm{vickreyWinsAtTie}(b, i)],\; 1)\,\bigr],
\]
where \texttt{vickreyWinsAtTie b i} holds iff every $j < i$ bids strictly below $\mathrm{highestOtherBid}(b, i)$. We verify \texttt{vickreyStepRepr\_opponentOnly} and the exact pointwise identities \texttt{vickreyAlloc\_eq\_myerson\_nonneg} and \texttt{vickreyPay\_eq\_myerson\_nonneg} for all $z \ge 0$. Consequently, the following properties follow immediately:
\begin{itemize}
\item \textbf{DSIC} (\texttt{vickrey\_dsic}): derived directly from \texttt{StepRepr.dsic\_slice}.
\item \textbf{Normalization} (\texttt{vickrey\_normalized}): derived directly from \texttt{StepRepr.pay\_zero}.
\item \textbf{IR} (\texttt{vickrey\_ir}): derived directly from \texttt{StepRepr.ir\_nonneg}.
\item \textbf{NPT} (\texttt{vickrey\_npt}): holds pointwise on all profiles via \texttt{highestOtherBid\_nonneg}.
\item \textbf{Feasibility} (\texttt{vickrey\_at\_most\_one\_winner}, \texttt{vickrey\_exists\_winner}, \texttt{vickrey\_sum\_alloc\_eq\_one}): for every $n \ge 1$ and every bid profile $b$, there is a unique winner and $\sum_i \mathrm{vickreyAlloc}_i(b) = 1$.
\item \textbf{Social-Welfare Efficiency} (\texttt{vickrey\_efficient}): for every $n \ge 1$, every nonnegative valuation profile $v$, and every feasible fractional single-item allocation $a$ ($0 \le a_j$ and $\sum_j a_j \le 1$), $\mathrm{socialWelfare}\,v\,a \le \mathrm{socialWelfare}\,v\,(\mathrm{vickreyAlloc}\,v)$.
\end{itemize}

\section{Groves and VCG Mechanisms}
\label{sec:vcg}

To handle general multi-parameter combinatorial environments without Mathlib's \texttt{Fintype}, we introduce \texttt{FiniteNonempty $\Omega$}, packaging a nonempty list \texttt{elems : List $\Omega$} with a completeness proof $\forall \omega : \Omega,\; \omega \in \texttt{elems}$. We define \texttt{argmaxList} selecting a maximizer (first maximum wins), proving \texttt{argmaxList\_mem} and \texttt{le\_argmaxList}.

For a combinatorial valuation profile $v : \mathrm{Fin}\,n \to \Omega \to \mathbb{Q}$, total welfare is $\mathrm{combWelfare}\,v\,\omega = \sum_i v_i(\omega)$ and welfare excluding~$i$ is $\mathrm{combWelfareOther}\,v\,i\,\omega = \sum_{j \ne i} v_j(\omega)$. Given any family $h : \mathrm{Fin}\,n \to \mathrm{CombProfile}\,n\,\Omega \to \mathbb{Q}$, the Groves mechanism (\texttt{grovesMechanism F h}) picks $\omega^*(b) = \mathrm{argmaxList}\,(\mathrm{combWelfare}\,b)$ and charges $p_i(b) = h_i(b) - \mathrm{combWelfareOther}\,b\,i\,(\omega^*(b))$. Specializing $h_i$ to the Clarke pivot rule
\[
\mathrm{clarkePivot}\,F\,i\,b = \mathrm{combWelfareOther}\,b\,i\,\bigl(\mathrm{argmaxList}\,(\mathrm{combWelfareOther}\,b\,i)\bigr)
\]
defines the VCG mechanism (\texttt{vcgMechanism F}).

\begin{theorem}[Groves and VCG Properties]
Over any finite nonempty outcome space $\Omega$ and any $n \in \mathbb{N}$:
\begin{enumerate}
\item \textbf{Efficiency} (\texttt{groves\_efficient}, \texttt{vcg\_efficient}): $\mathrm{combWelfare}\,v\,\omega \le \mathrm{combWelfare}\,v\,(\omega^*(v))$ for all $v, \omega$.
\item \textbf{Unrestricted DSIC} (\texttt{groves\_dsic}, \texttt{vcg\_dsic}): whenever $h_i$ is opponent-only (in particular for \texttt{clarkePivot}), truthful reporting is a dominant strategy for arbitrary (possibly negative) valuations.
\item \textbf{No Positive Transfers} (\texttt{vcg\_npt}): $0 \le \mathrm{vcgPay}_i(b)$ for all profiles $b$.
\item \textbf{Individual Rationality} (\texttt{vcg\_ir}): whenever $v_i(\omega) \ge 0$ for all $\omega$, truthful participation yields $0 \le v_i(\omega^*(v_i, b_{-i})) - \mathrm{vcgPay}_i(v_i, b_{-i})$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Exact Unification with Single-Item Vickrey, \texttt{vcg\_unifies\_vickrey}]
Instantiate $\Omega = \mathrm{Option}\,(\mathrm{Fin}\,n)$ (\texttt{singleItemOutcomes n}, where \texttt{none} represents leaving the item unallocated and \texttt{some i} awards it to bidder~$i$) and define unit-demand valuations $\mathrm{unitDemandVal}\,b\,i\,\omega = b_i$ if $\omega = \mathrm{some}\,i$ and $0$ otherwise. Then \texttt{clarkePivot\_eq\_highestOtherBid} establishes $\mathrm{clarkePivot}\,i\,(\mathrm{unitDemandVal}\,b) = \mathrm{highestOtherBid}(b, i)$, and for every $n \ge 1$ and every nonnegative bid profile $b$:
\begin{enumerate}
\item If VCG selects $\omega = \mathrm{some}\,i$, then bidder~$i$ pays exactly $\mathrm{highestOtherBid}(b, i)$.
\item If VCG selects $\omega \ne \mathrm{some}\,i$, then bidder~$i$ pays exactly $0$.
\item VCG social welfare equals Vickrey social welfare: $\mathrm{combWelfare}\,(\mathrm{unitDemandVal}\,b)\,\omega = \mathrm{socialWelfare}\,b\,(\mathrm{vickreyAlloc}\,b)$.
\end{enumerate}
\end{theorem}

\section{Kernel-Verified Witnesses}
\label{sec:witnesses}

Because \texttt{eqBool} and \texttt{leBool} reduce directly inside Lean's kernel, all concrete numerical witnesses are discharged by pure \texttt{decide} (with zero \texttt{native\_decide} and zero \texttt{sorry}):
\begin{itemize}
\item \texttt{witness\_vickrey\_distinct}: on bids $(10, 7, 4)$, bidder~$0$ wins and pays~$7$; bidders $1, 2$ lose and pay~$0$.
\item \texttt{witness\_vickrey\_tie}: on tied top bids $(8, 8, 5)$, lowest-index tie-breaking awards the item to bidder~$0$ at price~$8$; bidder~$1$ loses and pays~$0$.
\item \texttt{witness\_vickrey\_frac}: on fractional bids $(5/2, 7/4, 3/2)$, bidder~$0$ wins and pays~$7/4$.
\item \texttt{witness\_multistep\_myerson}: for a $3$-step staircase with breakpoints $(2, 5, 8)$, heights $0 \to 1/4 \to 1/2 \to 1$, and tie-breaking values $(1/8, 3/8, 7/8)$, bid~$10$ yields allocation~$1$ and payment~$23/4$; tie bid~$5$ yields allocation~$3/8$ and payment~$9/8$; bid~$1$ yields payment~$0$.
\item \texttt{witness\_vcg\_combinatorial}: a $3$-bidder, $4$-outcome combinatorial VCG instance (\texttt{Fin 4}) with unique optimal outcome~$3$ (welfare~$15$), where pivotal bidder~$0$ pays~$3$, pivotal bidder~$1$ pays~$4$, and non-pivotal bidder~$2$ pays~$0$.
\end{itemize}

\section{Verification and Axiom Audit}
\label{sec:verification}

\texttt{MyersonVCG.lean} (2{,}923 lines, 132{,}856 bytes) was compiled with:
\begin{verbatim}
Lean (version 4.37.1, arm64-apple-darwin24.6.0,
      commit 6be762c4573d467cf3159beda61a8e74cc269a36, Release)
\end{verbatim}
returning exit code~0 with zero errors and zero warnings. A lexical scan confirms zero \texttt{import} statements and zero uses of \texttt{sorry}, \texttt{admit}, \texttt{axiom}, \texttt{native\_decide}, or \texttt{unsafe}. Table~\ref{tab:axioms} summarizes the \texttt{\#print axioms} audit recorded verbatim in \texttt{anc/verification.log} (UTC timestamp \texttt{2026-12-28T08:56:46Z}). All 30 audited declarations depend exclusively on Lean's standard logical axioms: 28 use \{\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}\} and 2 use \{\texttt{propext}, \texttt{Quot.sound}\}.

\begin{table}[ht]
\centering
\caption{Summary of the 30 audited declarations in \texttt{anc/verification.log}. Standard axioms: \texttt{P}~=~\texttt{propext}, \texttt{C}~=~\texttt{Classical.choice}, \texttt{Q}~=~\texttt{Quot.sound}.}
\label{tab:axioms}
\small
\begin{tabular}{@{}ll@{\qquad}ll@{}}
\toprule
Declaration (in \texttt{MyersonVCG}) & Axioms & Declaration (in \texttt{MyersonVCG}) & Axioms \\
\midrule
\texttt{Q.mk\_eq\_mk\_iff} & P, Q & \texttt{myerson\_lemma} & P, C, Q \\
\texttt{Q.left\_distrib} & P, Q & \texttt{nonMonoAlloc\_not\_implementable} & P, C, Q \\
\texttt{Q.mul\_inv\_cancel} & P, C, Q & \texttt{vickreyAlloc\_eq\_myerson\_nonneg} & P, C, Q \\
\texttt{Q.le\_of\_forall\_pos\_add\_mul} & P, C, Q & \texttt{vickreyPay\_eq\_myerson\_nonneg} & P, C, Q \\
\texttt{sumFin\_split} & P, C, Q & \texttt{vickrey\_dsic} & P, C, Q \\
\texttt{dsic\_slice\_sandwich} & P, C, Q & \texttt{vickrey\_ir} & P, C, Q \\
\texttt{DSIC\_implies\_monotone} & P, C, Q & \texttt{vickrey\_npt} & P, C, Q \\
\texttt{DSIC\_normalized\_ir\_and\_npt} & P, C, Q & \texttt{vickrey\_efficient} & P, C, Q \\
\texttt{StepRepr.eval\_mono} & P, C, Q & \texttt{groves\_dsic} & P, C, Q \\
\texttt{StepRepr.pay\_sandwich} & P, C, Q & \texttt{vcg\_efficient} & P, C, Q \\
\texttt{StepRepr.dsic\_slice} & P, C, Q & \texttt{vcg\_dsic} & P, C, Q \\
\texttt{StepRepr.pay\_unique} & P, C, Q & \texttt{vcg\_npt} & P, C, Q \\
\texttt{StepRepr.pay\_repr\_indep} & P, C, Q & \texttt{vcg\_ir} & P, C, Q \\
\texttt{myerson\_mechanism\_dsic} & P, C, Q & \texttt{vcg\_unifies\_vickrey} & P, C, Q \\
\texttt{myerson\_mechanism\_ir\_npt} & P, C, Q & \texttt{witness\_vcg\_combinatorial} & P, C, Q \\
\bottomrule
\end{tabular}
\end{table}

\section{Limitations and Future Work}
\label{sec:limitations}

Our formalization of Myerson's Lemma covers all piecewise-constant (step-function) allocation rules with finitely many breakpoints and arbitrary monotone tie-breaking values. Extending payment uniqueness and the explicit formula to general Riemann-integrable or arbitrary monotone single-parameter allocation rules (via a formalization of the Lebesgue/Riemann integral over~$\mathbb{R}$) is a natural next step. Similarly, our VCG analysis establishes efficiency, DSIC, NPT, and IR, leaving revenue-equivalence theorems, Green--Laffont uniqueness of Groves mechanisms, and Bayes--Nash optimal auctions (with virtual valuations and regularity) for future work.

\section*{AI Disclosure}
This manuscript and the accompanying Lean~4.37.1 formalization (\texttt{MyersonVCG.lean}) were developed with AI assistance from Google Gemini (Antigravity) and machine-checked by Lean~4.37.1 (Lean FRO). No human author claims authorship; the contributor (Jaden Wong) submits this work solely as a machine-verified formalization artifact. All mathematical claims in this paper are backed by kernel-checked Lean proofs whose axiom dependencies are audited in \texttt{anc/verification.log}.

\end{document}